\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{tikz,needspace}
\definecolor{ink}{HTML}{164E62}
\definecolor{seam}{HTML}{A53A23}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={A continuum of pure-state pairs on a density-one subgraph of the cubic lattice},
pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, pure states, spin glass, Gibbs measures, site dilution}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\G}{\mathcal G}
\newcommand{\PP}{\mathcal P}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\atanh}{artanh}
\DeclareMathOperator{\dist}{dist}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\allowdisplaybreaks[1]
\tikzset{every picture/.append style={line width=0.6pt}}
\title{\bfseries A continuum of pure-state pairs on a\\ density-one subgraph of the cubic lattice}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{\small January 2027\quad\href{https://doi.org/10.5281/zenodo.25875612}{\nolinkurl{https://doi.org/10.5281/zenodo.25875612}}}
\begin{document}
\maketitle

\begin{abstract}
We construct a deterministic one-ended induced subgraph of the cubic lattice with density one uniformly over translates. At a fixed positive temperature the zero-field Edwards--Anderson model with independent standard Gaussian bonds on this graph almost surely has a Cantor set of pure states. At every site the absolute mean spin is positive and distinguishes all members of the set. For blocks of any fixed size, the total variation diameter of the marginals of all Gibbs states has vanishing spatial average, almost surely in centered cubes and in expectation uniformly over translates. Inserting a set of degree-two sites of zero density gives a graph with a unique Gibbs state at the same temperature and with all old bonds retained. For any prescribed minimum separation of the insertions, the graphs can be chosen at each sufficiently low positive temperature. Infinitely many paths connect each of countably many ordered pieces to a common background. Their effective interactions are absolutely summable. We use finite changes of the Gaussian bonds to detect the choice of a distant pure state at a given spin.
\end{abstract}

\section{One spin and a spatial average}

How much can a single spin tell us about an infinite-volume state? We give an example where the magnitude of its mean distinguishes a continuum of pure states, whichever site we choose. At the same time, if we choose a site uniformly in a growing centered cube, even the joint law in a fixed neighborhood of that site becomes insensitive on average to the choice of Gibbs state.

We use the zero-field Edwards--Anderson model \cite{EA}. On an induced subgraph of \(\Z^3\) every nearest-neighbor edge between occupied sites is present. The spins are \(\sigma_x=\pm1\) and the bonds \(J_e\) are independent standard Gaussians. At inverse temperature \(0<\beta<\infty\) a Gibbs state has, on each finite vertex set \(\Lambda\) given the exterior spins, conditional weights proportional to
\[
 \exp\bigg(\beta\sum_{e=xy:\, e\cap\Lambda\ne\varnothing}
                     J_e\sigma_x\sigma_y\bigg).
\]
We use the weak topology on spin laws. A \emph{pure state} is an extreme point of the convex set of Gibbs states. Simultaneous spin reversal takes a pure state \(\mu\) to a pure state \(\bar\mu\). Write \(m_x(\mu)=\mu(\sigma_x)\).

We identify an induced graph with its vertex set. For a graph \(A\) let \(\G_A\) denote its Gibbs states at the given bonds. Put \(C_b(z)=z+[-b,b]^3\) for \(z\in\Z^3\) and integer \(b\ge0\), and let
\begin{equation}\label{eq:diam}
 \Delta_b(z)=\sup_{\mu,\nu\in\G_A}
     \big\|\mu|_{A\cap C_b(z)}-\nu|_{A\cap C_b(z)}\big\|_{\TV}.
\end{equation}
Here the restriction is a marginal and total variation is the supremum of the absolute probability difference over events. An empty block has diameter zero. Centers run over the ambient lattice. Cubes are axis-aligned, and ambient distances use the maximum norm. A connected infinite graph has \emph{one end} if deleting any finite vertex set leaves exactly one infinite component.

\Needspace{9\baselineskip}
\begin{theorem}\label{th:main}
Set
\[
 d_* = 1+\frac{\log 3}{\log(2\cdot509/500)} .
\]
Fix \(d_*<\kappa<3\) and an integer \(s\ge2\). For every sufficiently large finite \(\beta\) there are deterministic connected one-ended induced graphs \(A\subset B\) in \(\Z^3\) with the following properties. Draw the bonds on \(B\) and use their restriction on \(A\).
\begin{enumerate}
\item In every cube \(W\) of side \(r\ge1\),
\begin{equation}\label{eq:counts}
 |W\cap(\Z^3\setminus A)|\le C r^{2+\kappa/3},
 \qquad |W\cap(B\setminus A)|\le C r^\kappa .
\end{equation}
The sites of \(B\setminus A\) have degree two in \(B\) and mutual distances at least \(s\).
\item Almost surely \(B\) has a unique Gibbs state and \(A\) has a compact set \(\mathcal C\) of pure states homeomorphic to \(\{0,1\}^{\mathbb N}\). Simultaneously for every \(x\in A\), the function \(\mu\mapsto |m_x(\mu)|\) is strictly positive and injective on \(\mathcal C\). In particular \(A\) has continuum many pairs of pure states related by spin reversal.
\item For each integer \(b\ge0\), in every such cube \(W\),
\begin{equation}\label{eq:sum}
 \sum_{z\in W\cap\Z^3}\E\Delta_b(z)\le C_b r^\kappa .
\end{equation}
Almost surely, simultaneously for every integer \(b\ge0\),
\begin{equation}\label{eq:as}
 \sum_{z\in[-r,r]^3\cap\Z^3}\Delta_b(z)\le C_{b,J} r^\kappa
 \qquad (r\ge1).
\end{equation}
\end{enumerate}
There is also a choice with maximum degree three in both graphs. In this version replace the first bound in \eqref{eq:counts} by a common strictly positive asymptotic density in centered cubes and a uniform bound on the distance from every lattice site to \(A\). All other assertions hold unchanged.
\end{theorem}

The graphs may depend on \(\kappa,s,\beta\) and are fixed before sampling the disorder. Since \(2+\kappa/3<3\), both graphs in the first construction have density one uniformly over translates. Dividing \eqref{eq:as} by the number of centers gives a bound of order \(r^{\kappa-3}\). For \(b=0\) at any occupied center the diameter is positive, since two states in \(\mathcal C\) have different one-spin laws there. The size of that difference can depend strongly on the center.

\subsection{From one asymmetric state to many pairs}

The stationary dilution theorem of \cite[Theorem~2]{Cubic} gives a random connected induced graph of positive density on which some Gibbs state differs from its flip. The infinite pair in \cite[theorem \emph{Infinite pair}]{Sparse} gives deterministic nested graphs with broken spin-flip symmetry on the smaller graph and uniqueness after well-separated insertions. We use the edge replacements of that paper. The question here is how to accommodate infinitely many choices of phase on a single graph with one end, and how to see those choices at the same site.

Several constructions illuminate different parts of the question. Abraham, Newman and Shlosman~\cite[Theorems~1--4]{ANS} obtain a continuum of states from interfaces in a ferromagnetic half-plane. White and Fisher~\cite[pp.~2--3]{WF} proposed using separately orientable clusters in a spin glass, with differences visible on a macroscopic scale. See also Read's discussion of slabs~\cite[\S IV.C]{Read}. Chen~\cite[\S\S2, 5--8]{Chen} studies pure states indexed by layer orientations in a mixed model on \(\Z^5\) with random fields. Here only the choice of occupied sites varies. The bonds all have the same centered Gaussian law, and the distinction visible at every fixed site can disappear under spatial averaging.

Imagine first a disjoint union of countably many infinite graphs, each with a pair of asymmetric pure states. One can choose either state on each component and take their product. A single spin then sees only one choice. We join each component to a common background by paths long enough that the sum of the absolute effective interactions is finite. Reweighting by this interaction preserves the pure states in bijection. Yet the paths are numerous enough that every infinite part left after a finite deletion stays connected to infinity through the background.

To distinguish states at a prescribed spin, we show that its mean cannot be constant on any relatively open part of the pure states. For Gaussian bonds, such constancy would persist for the states in that part under every common finite change of bonds. We can then disconnect a distant component by a limit of finite changes and reconnect it by just one path. The two choices there give opposite nonzero means at our spin. A nested choice of neighborhoods turns this argument into simultaneous separation at all sites.

Sections~\ref{sec:ingredients}--\ref{sec:geometry} construct the graphs. The ordered pieces and the paths to them occupy few sites in every cube. To obtain density one we fill large regions with finite boxes, each attached at just one vertex. Section~\ref{sec:influence} bounds the effect of changing states even for spins deep in these boxes. Sections~\ref{sec:products}--\ref{sec:separate} prove the assertions about pure states.

\section{An ordered piece with a prescribed subdivision}\label{sec:ingredients}

In auxiliary models we include the inverse temperature in an interaction \(K_e\), so the edge contributes \(K_e\sigma_x\sigma_y\) to the exponent. Write \(H[n]\) for the graph obtained from \(H\) by replacing each edge by a path of \(n\) edges with fresh interior. A graph of maximum degree at most three is called subcubic. Write \(B_H(x,r)\) for a closed ball in graph distance.

A finite zero-field piece with terminals \(u,v\) contributes, after summing its interior, a constant times \(\exp(K\sigma_u\sigma_v)\), by spin reversal. Its free terminal correlation is \(\tanh K\). For pieces in series these correlations multiply, by summing each junction spin \cite[\S III, (3.1)]{CE}. For a finite piece with only one attachment the sum is constant. We explain the corresponding operations on infinite Gibbs states in Section~\ref{sec:influence}.

\subsection{Two interaction laws on the same edge}

We use \cite[\S\S2, 6, especially the proposition \emph{Two laws from one network}]{Sparse}. Fix \(v>0\), a weak neighborhood \(\mathcal U\) of \(N(0,v^2)\) and the separation \(s\). For all sufficiently large finite \(\beta\) that construction gives two nested finite connected networks with common degree-one terminals. They replace a lattice edge after dilating its endpoints by an integer \(D\). With standard Gaussian bonds at \(\beta\) their terminal interactions have symmetric laws \(P_0,P_1\) satisfying
\begin{equation}\label{eq:laws}
 P_0\in\mathcal U,\qquad p=\E_{P_1}\tanh|K|<1/4,
 \qquad \E_{P_1}|K|<\infty .
\end{equation}
Indeed the middle condition specifies a weak neighborhood of the point mass at zero. The first stem bond changes the sign of \(K\) when its own sign changes, and the series rule gives \(|K|\le\beta |J_{\rm stem}|\), proving integrability as in \cite[\S7, opening paragraph]{Sparse}. We call version 0 strong and version 1 weak, referring to their laws.

The same replacement, up to orientation, works on every edge of any subcubic lattice graph, including an infinite one \cite[\S6.2]{Sparse}. Distinct interiors have no contacts, the copies meet only at shared endpoints, and the result is an induced subcubic lattice graph. At fixed parameters their diameters are bounded. The additional sites in version 1 have just two neighbors, both retained in version 0, and are \(s\)-separated even across copies. Thus any mixture of the two versions is realized by deleting the unwanted additional sites from the graph with version 1 everywhere. Distinct copies use disjoint bond sets. We use the common bonds within a copy and need no independence between its two versions.

\subsection{Order before choosing the lattice routes}

We must choose a routing length using only a growth bound, then find a graph that orders with exactly that subdivision. For a finite graph \(F\) with independent interactions of law \(P\), put
\[
 Q_P(F)=\frac{1}{|F|^2}\sum_{x,y\in F}\E_P\ang{\sigma_x\sigma_y}^2 ,
\]
with free boundary and zero field. This is the mean squared overlap of two independent replicas at the same interactions, by expansion of the square.

\begin{lemma}\label{lem:order}
For each \(d_*<d<3\) there is \(C_d\) with the following property. For every integer \(n\ge1\) there are \(v>0\) and a weak neighborhood \(\mathcal U\) of \(N(0,v^2)\) such that for every symmetric law \(P\in\mathcal U\) there are finite connected simple subcubic graphs \(H_j\) with \(|H_j|\to\infty\) and
\begin{equation}\label{eq:order}
 |B_{H_j}(x,r)|\le C_d(1+r)^d\quad(x\in H_j,\ r\ge0),
 \qquad Q_P(H_j[n])\ge 1/2 .
\end{equation}
\end{lemma}

\begin{proof}
We give the parameter choices in the proof of \cite[\S5, proposition \emph{Ordered graphs for nearby laws}]{Sparse} that yield this form. That paper uses \(d=2.8\) in \S3.2 and chooses a particular routed length at the end of \S5.3. We use the full range in the theorem \emph{Order after equal subdivision} of the shared supplement \cite[Theorem~1, \S\S6--10]{Net} and stop before routing.

We recall the two objects in the induction of \cite[\S\S6--9]{Net}. A wire is a two-terminal network that transmits a correlation with large second moment. A chamber consists of meshes joined recursively by contacts made from earlier wires. Its degree-two attachment sites are called sockets. A large wire in turn uses chambers to supply well-separated sites at each end.

Write \(p_0\) for the wire size exponent, \(\theta\) for the socket parameter and \(q_0\) for the growth exponent at a free socket. Following \cite[\S\S6, 7.1]{Net}, choose \(d_*<p_0<d\), then \(0<\theta\le10^{-3}\) so small that
\[
 \nu=\frac{1-4\theta}{p_0},\qquad
 q_0=\frac{(1+2\theta)[3\theta+(1+2\theta)^9]}{\nu},
 \qquad (1+2\theta)q_0<d .
\]
This works because \(q_0\to p_0\). Take the spacing exponent of \cite[\S5.3]{Sparse} in the interval
\[
 \frac{p_0}{d}<\alpha<\frac{p_0}{(1+2\theta)q_0}.
\]
At wire height \(a\) the construction there has span at least \(T^a\), size at most \(A_0T^{p_0a}\) and, for a wire built from smaller wires, spacing greater than \(T^{\alpha a}\) among the chosen sockets in each end chamber, including its outgoing site. Here \(T>1\) is the fixed span of the amplification block. These noninitial wires are used only when \(T^a>\xi t\) for a fixed \(\xi>0\), where \(t\) is the thermal parameter of \cite[\S5.3]{Sparse}. There are at least \(cT^{p_0a/(1+2\theta)}\) free sockets per end chamber. The right inequality bounds the probability of a failed spacing test by \(O(T^{(\alpha q_0-p_0/(1+2\theta))a})=o(1)\) uniformly over these heights as \(t\to\infty\). The left inequality gives \(p_0/\alpha<d\) when the whole size is charged at radius at least \(T^{\alpha a}\). The recursion for size has fewer than \(T^{p_0}\) children. These are the choices for the free-socket and arbitrary-center counts of \cite[\S\S9--10]{Net}. They give a growth constant fixed before the subdivision length \(L\) and \(t\).

For clarity, the change of law in \cite[\S\S5.1--5.3]{Sparse} respects these geometric choices at every depth. Take \(L=n\) and \(v=nt\). The following three estimates there specify the neighborhood at fixed \(n,t\).
\begin{enumerate}
\item The bound \(\sup_b\E_P\sech^2(K+b)\le1/v\) holds by strict slack at the Gaussian, tightness and a finite net of translates on compact intervals. This gives the path, fan and bottom mesh estimates.
\item The two strict moment inequalities for \(\E_P|\tanh K|^j\), \(j=2,3\), persist by bounded continuity. For \(M\) fresh contacts between two groups the interaction \(g\) clipped to \([-1,1]\), denoted by \(g'\), is centered by symmetry. The bounds in \cite[\S5.1]{Sparse} give, for some \(\gamma>0\),
\[
 M\E(g')^2\ge cM^{2\gamma},\qquad
 M\E|g'|^3+M\Prob(g\ne g')\le CM^{-\gamma}.
\]
These are the inputs to the random-contact estimate of \cite[\S8.2]{Net}, which uses the linear positivity estimate of Chan \cite[Theorem~3]{Chan}. The probability of any clipping pays for the change back to the original contacts.
\item At a wire step, the rigid amplification bound of \cite[\S6.2]{Net} allows any symmetric child law satisfying the induction hypothesis. As in \cite[\S5.2]{Sparse}, only the fixed finite number of fresh arm interactions is coupled to Gaussians. In that section's notation the threshold for the scaled magnitude is \(H\), the permitted failure probability is \(\delta\), and \(w\) ranges in a fixed interval \([D_0,2D_0]\) with \(D_0>0\). After this coupling the rigid magnitude is at least \(5wH/4\) outside the stated exceptional events. The positive minimum of \(\tanh(5wH/4)-\tanh(wH)\) pays for the change to separate attachment sites, with total failure probability at most \(5\delta/8\). Thus the original induction bound is recovered at each step. The coupling error does not have to cover a growing collection of child graphs.
\end{enumerate}
The resulting chamber estimate of \cite[\S\S3.4, 5.1]{Sparse} bounds the squared overlap deficit on \emph{all} physical sites by \(O((\log t)^{-1/4})\), uniformly in depth. The same estimate on available attachment sites supplies the next wire step. Take \(t\) large enough for these estimates and deficit \(1/2\), then intersect the three neighborhoods. At increasing depths take the deterministic chambers selected by averaging in that proof as \(H_j\). Their sizes diverge and the growth count above applies, giving \eqref{eq:order}.
\end{proof}

\subsection{A marked limit}

For any countable locally finite graph the Gibbs set is nonempty compact and convex. Indeed spin laws form a compact metrizable space, and finite-volume limits satisfy the conditional identities tested against exterior cylinder functions. These tests involve only finitely many spins and couplings. In particular the graph of the Gibbs set as a function of the interactions is closed.

For finite changes \(K_e\mapsto K_e+\delta_e\), put \(\sigma_e=\sigma_x\sigma_y\) for \(e=xy\). The change of state is the tilt
\begin{equation}\label{eq:tilt}
 T_\Psi\mu(f)=\frac{\mu(f e^\Psi)}{\mu(e^\Psi)},
 \qquad \Psi=\sum_e\delta_e\sigma_e .
\end{equation}
See Newman, Read and Stein \cite[p.~2, (3)]{NRS}. Conditioning on a finite region cancels all terms supported outside, proving the Gibbs identities for the changed interactions. The inverse is \(T_{-\Psi}\), and the map commutes with spin flip. Both maps preserve nontrivial convex decompositions with the weights reweighted in proportion to the positive normalizing factors. In particular they preserve purity.

\begin{lemma}\label{lem:limit}
For \(n,P\) as in Lemma~\ref{lem:order} there exists an infinite connected rooted simple subcubic graph \(H\) with the same ball bound such that \(H[n]\) with independent interactions of law \(P\) almost surely admits a Gibbs state different from its flip.
\end{lemma}
\begin{proof}
Use the rooted correlation argument of \cite[\S8]{Sparse} and \cite[proof of Theorem~3]{Net}. By \eqref{eq:order} some row of the matrix of expected squared correlations on \(H_j[n]\) has average at least \(1/2\). Mark that vertex before sampling interactions. If it is an old vertex root \(H_j\) there. Otherwise record its position on an oriented old edge and root at the first endpoint. Bounded degree and fixed \(n\) allow a subsequence on which every fixed rooted ball with the mark stabilizes up to isomorphism. The limit \(H\) is infinite by connectedness and size divergence. It inherits the ball bound at every center, and the mark defines \(x\in H[n]\).

Let \(M_k(x)\) be the largest absolute mean at \(x\) in the open intrinsic ball of radius \(k\) about it, over fixed spins on the sphere. In each finite subdivision the absolute correlation with any partner outside the open ball is at most this maximum, by conditioning. The number of closer partners is bounded at fixed \(k\). The law of the maximum stabilizes, so \(\E M_k(x)^2\ge1/2\) on \(H[n]\). The maxima decrease by conditioning. With positive probability the limit is positive, and then a weak limit along maximizing boundary choices gives an asymmetric Gibbs state.

As in \cite[\S2.1]{Cubic}, existence of such a state is measurable. Some odd finite spin monomial must have nonzero mean, and for each one the maximal absolute mean over Gibbs states is the limit of finite boundary maxima. Conditioning gives one inequality and taking a subsequence of maximizers gives the other. By \eqref{eq:tilt} existence is unchanged by any finite alteration of the interactions. Independence gives probability one. No density assumption on the law \(P\) enters this step.
\end{proof}

\section{Placing the copies and their connecting paths}\label{sec:placement}

We need room for countably many copies of \(H[2]\), with paths from selected edge midpoints to a background graph. The factor two reserves an incidence at each midpoint. We first control how many vertices of this whole system can lie near an arbitrary cube.

\begin{lemma}[Occupancy at every scale]\label{lem:place}
Suppose \(0\le q<\lambda<3\) and a countable connected graph \(U\) satisfies \(|B_U(x,r)|\le C(1+r)^q\) for all centers and radii. There is a map \(f:U\to\Z^3\) with edge increments of maximum norm at most one and
\begin{equation}\label{eq:occupancy}
 \#\{u\in U:f(u)\in W\}\le C'(1+r)^\lambda
\end{equation}
for every cube \(W\) of side \(r\ge0\), with \(C'\) depending only on \(C,q,\lambda\).
\end{lemma}

\begin{proof}
Use the refinement in \cite[\S3.2, proof of \emph{Placement with prescribed images}]{Net} without prescribed images. Take \(q<z<\lambda\), then \(a<1\) close enough to one that \(az>q\) and \(z/a<\lambda\). Choose \(\epsilon>0\) so that
\[
 3(1-\epsilon-a)>z(1-a).
\]
For a finite graph with the indicated growth and a real placement with at most \(R^z\) images per side-\(R\) cube, the step there gives at most \((R^a)^z\) images per side-\(R^a\) cube. This holds for all sufficiently large \(R\) within a total Lipschitz bound one. It adds at most \(2R^{-\epsilon}\) to the Lipschitz constant.

We also need the bound on motion at this particular step. In the construction of \cite[\S\S3.1--3.2]{Net}, using the random shifts of \cite{MPX}, the multiplier for marks is one. Each coordinate shift at \(x\) has the form
\[
 R^{-\epsilon}\max_u
       \{\min(X_u,R/4)-\dist_U(u,x)\},
\]
where the \(X_u\) are nonnegative clocks. The term \(u=x\) and the cap put this shift in \([0,R^{1-\epsilon}/4]\). This controls movement relative to earlier placements even for vertices far apart in the graph.

Choose \(R_0\) large and put \(R_{i+1}=R_i^{1/a}\). On a finite induced ball of \(U\) start with the constant map at a scale \(R_j\) with \(R_j^z\) at least the number of vertices. The same growth bound holds since intrinsic distances in the ball cannot decrease. Refine down to \(R_0\). The sum of \(2R_i^{-\epsilon}\) over \(i\ge1\) can be made at most one by increasing \(R_0\). After any visited scale \(R_i\) the remaining displacements sum to at most \(R_i\), since the successive bounds decrease by a factor at most \(R_0^{-(1-a)(1-\epsilon)}\). Thus the vertices ending in a given side-\(R_i\) cube lay at that stage in its concentric triple. A bounded cover gives \(O(R_i^z)\) vertices, uniformly in \(j\).

For \(R_i\le r<R_{i+1}\) use the larger scale and \(R_{i+1}^z\le r^{z/a}\). Above the top scale the total count suffices, and below \(R_0\) there is a constant bound. Flooring the coordinates enlarges each test side by at most one and gives unit edge increments. Translate to put a fixed root at zero. Along expanding balls each fixed vertex now has finitely many possible positions, so a diagonal subsequence gives the desired map on \(U\). Any failure of \eqref{eq:occupancy} has a finite witness.
\end{proof}

\subsection{Bridges in every infinite component}

Fix
\[
 d_*<d<q<\lambda<\kappa .
\]
Use \(C_d\) of Lemma~\ref{lem:order}. For now \(H\) can be any infinite connected rooted simple subcubic graph with this growth bound. All placement constants below are uniform over that choice.

Take disjoint copies \(X_i\) of \(H[2]\), \(i\ge1\). For placement only, join their roots by single edges to the vertices numbered \(2^i\) on an auxiliary half-line starting at \(o\). Call this temporary graph \(U_0\). Its balls have size \(O((1+r)^q)\). Subdivision by two preserves the bound of exponent \(d\) up to a constant, by counting the old vertices and their incident edges. An interval of length \(2r\) on the half-line contains \(O(\log(2+r))\) attachments. A ball meets at most these copies and its starting copy, with intersections bounded by intrinsic balls of radius \(2r\), since each copy has only one exit.

At each new midpoint \(w\) of an edge in a copy put
\begin{equation}\label{eq:length}
 l(n)=2+\lceil(\log(2+n))^2\rceil,\qquad
 l_w=l(\dist_{U_0}(o,w)).
\end{equation}
Greedily choose a maximal disjoint family of the balls \(B_{U_0}(w,l_w)\), by enumerating their centers. Denote the selected centers by \(\mathcal I\). At each \(w\in\mathcal I\) append a path of \(l_w\) edges with a new free end, disjoint from the other paths. Call the temporary graph with the paths \(U\). We call the paths \emph{bridges}, referring to their eventual use as connections to the background.

The growth exponent \(q\) still suffices for \(U\). From a center in \(U_0\) and radius \(r\ge1\), the selected centers within \(r\) with \(l_w\le r\) have disjoint balls in the radius-\(2r\) ball. Each contains at least \(l_w+1\) vertices by infinitude and local finiteness. Their sizes pay for all those paths. At most one selected center within \(r\) has \(l_w>r\), since its ball contains the test center. It contributes at most \(r\) path vertices. From a path vertex, count the portion of that path within \(r\) and, if reached, a radius-\(r\) ball about its attachment.

\begin{lemma}\label{lem:escape}
In each \(X_i\), every infinite component after deletion of any finite vertex set contains infinitely many members of \(\mathcal I\).
\end{lemma}
\begin{proof}
Take a simple infinite ray in that component, which exists by local finiteness. Its midpoints have distances \(n\) from \(o\) tending to infinity. By maximality each midpoint has a ball intersecting a selected ball, possibly its own. If the selected center is at distance \(m\) from \(o\), then
\[
 |m-n|\le l(m)+l(n).
\]
Since \(l(k)=o(k)\), we have \(m\to\infty\), \(m/n\to1\), and the distance between the two centers is \(o(n)\). Reaching the fixed root of this copy or any of the deleted vertices from the midpoint costs at least \(n-O(1)\) steps. Hence a shortest path to the selected center stays in the component for all sufficiently large \(n\), and the selected centers escape every finite set.
\end{proof}

Apply Lemma~\ref{lem:place} to \(U\), write \(S=f(U)\), and fix an integer bound \(F_0\) for the fibers. Erase the auxiliary half-line and its incident edges, retaining \(S\) for estimates. The free end of each bridge will be identified with a separate vertex of the background at its assigned position. In particular the number of edges of the bridge will remain \(l_w\).

\section{One end and the two densities}\label{sec:geometry}

We describe the background before turning the placed edges into lattice paths. After deletion of any finite region, infinitely many intact bridges must still join each surviving infinite component of each ordered piece to the background. We also want the background to support large solid boxes without creating new connections between the ordered pieces. Figure~\ref{fig:pieces} shows the two kinds of attachment.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\tikzset{piece/.style={draw=ink,fill=ink!6,rounded corners=2pt,minimum height=7mm},
         pathwire/.style={draw=seam,line width=.95pt}}
\node[piece,minimum width=4.35cm] at (2.3,3.05) {ordered copy \(X_1\)};
\node[piece,minimum width=4.35cm] at (7.35,3.05) {ordered copy \(X_2\)};
\node at (10.05,3.05) {\(\cdots\)};
\node[piece,minimum width=10.25cm] at (5.25,1.05) {common background};
\foreach \x in {.7,1.65,3.9,5.7,6.65,8.95}{
 \draw[pathwire] (\x,2.7)--(\x,1.4);
 \fill[seam] (\x,2.7) circle (1.75pt);
 \fill[seam] (\x,1.4) circle (1.75pt);
}
\node at (2.8,2.05) {\(\cdots\)};
\node at (7.8,2.05) {\(\cdots\)};
\node[text=seam] at (4.8,2.05) {bridges};
\foreach \x/\w in {1.5/2.2,5.1/3.1,8.7/2.55}{
 \draw[ink] (\x,.70)--(\x,.05);
 \fill[ink] (\x,.70) circle (1.75pt);
 \node[piece,minimum width=\w cm] at (\x,-.30) {finite box};
}
\end{tikzpicture}
\caption{Incidences in the density-one construction. Each copy has infinitely many bridges to the background, with distinct endpoints there. Each solid box has a single attachment. The drawing suppresses subdivisions and the finite networks replacing lattice edges.}
\label{fig:pieces}
\end{figure}

\subsection{Two choices of background}

For the subcubic version start with the full integer cubic graph. For density one start with the following system of walls. Tile \([-1,1]^3\) by unit cubes. For dyadic \(R=1,2,4,\ldots\) use the side-\(R\) cubes of the grid \(R\Z^3\) making up the shell between \([-R,R]^3\) and \([-2R,2R]^3\). Cubes are closed with disjoint interiors. Split each cube of side \(h>1\) into eight children whenever its distance to \(S\) is at most \(h\), and repeat. Each initial cube takes finitely many steps. Every final tile of side \(h>1\) has distance greater than \(h\) from \(S\). Every point of \(S\) therefore lies on a unit tile boundary.

Use the union of all lattice sites and unit grid edges lying on the boundaries of the final tiles. In each initial cube the walls form a connected graph containing its entire grid boundary, by induction over the splits. The original cubes in a shell are face-connected and successive shells share their boundary, including the grid on it. The union over all shells outside any fixed dyadic cube is connected. The remaining interior is finite, which proves one-endedness even where different tile sizes meet.

At the horizontal center of the bottom face of each tile of side \(h\ge h_0\), add a vertical path of \(T\) unit steps up into the tile. Here \(T\) and the dyadic threshold \(h_0>4T\) will be chosen later. This remains a graph of maximum degree at most six. We omit these paths in the full cubic background.

\subsection{Degree, multiplicity and ends}

For either choice, replace each background vertex \(u\in\Z^3\) by a path of
\[
 m=6+F_0
\]
vertices placed at \(u\). Assign distinct vertices along this path to the incident background edges and to the bridge ends placed at \(u\). Identify each such end with its assigned vertex. This is possible since \(S\) lies on the walls in the tiled version and at most \(F_0\) ends have any one position. The resulting graph \(G\) is simple and subcubic. Each selected midpoint in a copy used just one spare incidence. The placement, still denoted by \(f\), has unit edge increments and fiber bound \(F=m+F_0\), independent of \(H,T,h_0\). Bound \eqref{eq:occupancy} is used only for the original \(U\).

The background remains one-ended under this splitting and the addition of finite paths. Indeed a finite deletion affects only finitely many original sites, which one may discard with their whole paths when finding a connected infinite remainder. There are only finitely many components after a finite deletion in a connected locally finite graph. Consequently all but finitely many surviving background vertices belong to its unique infinite component. Each copy is joined to the background by Lemma~\ref{lem:escape}. After any finite deletion, every infinite component left within a copy still has infinitely many intact bridges to distinct background vertices. An infinite simple ray in the remaining \(G\) either visits infinitely many background vertices or eventually lies in one copy, since the bridge interiors are disjoint finite paths. In either case it reaches, or belongs to the component of, the same infinite background. Thus \(G\) is connected and one-ended.

This argument for preservation of ends also applies to replacing edges by connected finite two-terminal networks and attaching locally finite families of finite pieces at single sites. In the original graph discard the finitely many damaged vertices and both endpoints of every damaged network. The infinite component left there lifts to a connected infinite subgraph. Outside it only finitely many original vertices and pieces remain, since each vertex meets just finitely many pieces.

\subsection{Routing and the order of choices}\label{sec:routes}

We use \cite[theorem \emph{Equal routing in three dimensions}, \S5]{Net}, with the subdivision length also given in \cite[\S5.3]{Cubic}. Take an even integer \(M\) and set \(L\) by
\[
 M\ge32(F\,101^3+1),\qquad L=40M .
\]
Then \(G[L]\) admits an induced realization in \(\Z^3\). Each vertex \(u\) of \(G\) has a lattice position of the form
\[
 2Mf(u)+(16c(u),0,0),\qquad 0\le c(u)<F\,101^3 ,
\]
with \(c(u)\) integral. The finite theorem suffices. On expanding finite induced subgraphs each vertex has only finitely many possible positions, and each edge has only finitely many possible paths by its length. Pass diagonally to stabilization. Any coincidence or unintended adjacency has a finite witness.

The choices can now be made without circularity.
\begin{enumerate}
\item From \(d,q,\lambda\) and the uniform constant \(C_d\) fix the placement bounds, then \(F,M,L\). Use Lemma~\ref{lem:order} with \(n=2L\) to choose \(v,\mathcal U\).
\item With these parameters and \(s\), fix any sufficiently large finite \(\beta\) and the replacement of \eqref{eq:laws}. The strong law \(P_0\) now specifies a choice of \(H\) by Lemma~\ref{lem:limit}. Form the copies, select the bridges and place \(U\).
\item The dilation \(D\) and the maximal diameter \(R_{\rm e}\) of a physical edge replacement are fixed. Put \(\rho=2MD\). Choose an integer
\[
 W_0\ge16DF\,101^3+DL+2R_{\rm e}+2\rho .
\]
For any choice of \(T,h_0\), all physical sites belonging to a vertex \(u\) of \(G\) or an incident edge lie within \(W_0\) of \(\rho f(u)\), by the position bound and the length of the route. We can thus choose the two tile parameters using \(W_0\) before forming and routing \(G\).
\end{enumerate}

In the routed graph \(G[L]\) replace each unit edge by the network of dilation \(D\). Use the weak version everywhere for \(B_0\). For \(A_0\) use the strong version exactly on the routed edges of the copies \(X_i\) and the weak version elsewhere. Each copy has \(2L\) unit edges per original edge of \(H\) before the last replacement, as required. Both physical graphs are connected, induced and one-ended. They are nested, and \(B_0\setminus A_0\) consists of the separated degree-two insertions.

The copies and bridges are all within \(W_0\) of \(\rho S\), including every inserted site. Only boundedly many physical sites need to be charged to any one vertex of \(U\), by bounded degree and the fixed sizes of the routes and replacements. Applying \eqref{eq:occupancy} to an enlarged and rescaled cube, these parts together cost \(O((1+r)^\lambda)\) sites in every cube of side \(r\).

\subsection{The subcubic version}

For the full cubic background put \(A=A_0\) and \(B=B_0\). There is a background vertex within bounded distance of every ambient site. Its density can be computed by assigning to each initial grid site the \(m\) vertices of its splitting path, the \(m-1\) internal edges and the three outgoing positive-direction grid edges. Each vertex gives one physical site, and each assigned edge gives the same fixed number of further sites, namely its \(L-1\) subdivision sites and the interiors of \(L\) weak replacements. Thus a fixed positive number \(N_0\) of background sites is assigned to each \(u\in\Z^3\), all within \(W_0\) of \(\rho u\). A side-\(r\) cube has a boundary error of \(O((1+r)^2)\) in this count. The other parts add \(O((1+r)^\lambda)\), counting any shared endpoints only once. Both densities are \(N_0/\rho^3>0\).

\subsection{Solid boxes through a single attachment}\label{sec:boxes}

For the tiled background choose positive integers \(T,b_0\) and a dyadic \(h_0\) with
\[
 \rho T>20W_0,\qquad b_0>\rho T+10W_0,\qquad
 h_0>4T,\qquad \rho h_0>20b_0 .
\]
Use physical coordinates, so a tile of original side \(h\) now has side \(\rho h\). The graphs \(A_0,B_0\) lie in the \(W_0\)-neighborhoods of the scaled walls and the scaled vertical paths. Indeed every image of \(U\) lies on a wall.

Consider a tile with \(h\ge h_0\), translate its bottom corner to zero and let \(c\) be the horizontal center. Among occupied sites of \(B_0\) at horizontal distance at most \(3W_0\) from \(c\) and height between \(0\) and \(\rho h/2\), choose one of greatest height, with deterministic tie breaking. Its height lies between \(\rho T-W_0\) and \(\rho T+W_0\). The lower bound follows from the endpoint of the vertical path. Above height \(W_0\) only that path and its expansion can reach the search region, so the chosen site is within horizontal distance \(W_0\) of \(c\) and belongs to the common weak background.

Extend a vertical lattice path upward from this site to height \(b_0\), and put in the solid lattice box
\[
 [b_0,\rho h-b_0]^3\cap\Z^3 .
\]
The upper endpoint of the path lies in the bottom face of the box. Add the same sites to both graphs. Maximality of the chosen height leaves no old site above it in or next to the column up to the box, since the search region covers at least one extra lattice step. At the chosen height the only neighbor of the first new site is the chosen vertex. The box clears the old graph by at least two lattice steps by the margin \(b_0\), even above the vertical path. The additions in distinct tiles stay separated inside their respective tiles. In particular no site of \(B_0\setminus A_0\) acquires a neighbor. Taking the induced graphs \(A,B\) gives finite additions at single vertices, preserving connectedness and one end.

\subsection{Counting the unoccupied sites}

In each scaled tile of original side \(h\) at most \(Ch^2\) lattice sites are missing from \(A\). For \(h\ge h_0\) only a layer of fixed thickness needs counting, and \(h<h_0\) costs a fixed larger constant. For a test cube of side \(r\ge1\), the number of intersecting tiles of a given dyadic side \(h\le r\), measured before scaling, is at most
\begin{equation}\label{eq:tiles}
 C\min\{(1+r/h)^3,(1+r)^\lambda\}.
\end{equation}
The grid gives the first bound. Only a bounded number of initial shell cubes have that side. Each other tile has a parent of side \(2h\) split because of a point of \(S\) within \(2h\) of the parent. After scaling this gives a point of \(\rho S\) within \(O(\rho h)\) of the test cube. A point accounts for only boundedly many parents at that scale, each with eight children. Bound \eqref{eq:occupancy} gives the second estimate.

Put \(h_*=r^{1-\lambda/3}\). Summing the missing sites over the dyadic sizes \(h\le r\) costs at most
\[
 C\sum_{h\le h_*} r^\lambda h^2
    +C\sum_{h_*<h\le r}r^3/h
 \le C' r^{2+\lambda/3}.
\]
For \(h>r\) every missing site lies within fixed distance of a wall plane, increasing this distance to cover \(h<h_0\) if needed. All such planes belong to the scaled dyadic grid of the smallest side greater than \(r\). Only boundedly many can be this close to the test cube, contributing \(O(r^2)\) sites. Since \(\lambda<\kappa\), this proves \eqref{eq:counts} together with the insertion count of Section~\ref{sec:routes}.

\section{Uniqueness and the spatial average}\label{sec:influence}

We now compare Gibbs states on the physical graphs by first reducing them to the sites of the routed graph \(G[L]\). These retained sites, at their dilated positions, are called anchors. In the density-one version an attachment of a solid box can itself lie inside an edge replacement, so we remove the boxes first.

\begin{lemma}[Elimination of finite interiors]\label{lem:eliminate}
Consider a locally finite family of finite zero-field pieces meeting the remaining graph at one or two vertices each, with disjoint interiors and no other contacts. Removing their interiors and using their effective interactions gives an affine homeomorphism of Gibbs sets by marginalization. Its inverse fills the interiors independently conditional on the retained spins, using their finite Gibbs kernels.
\end{lemma}
\begin{proof}
For any finite set of retained spins include the interiors of all incident pieces, a finite enlargement. In the conditional law on the enlargement, summing these interiors gives exactly the reduced kernel at the retained sites. All exterior dependence is then through retained spins. Furthermore the conditional law of any finite collection of whole interiors given the retained spins is forced to be the product of their kernels, by resampling just these interiors.

Conversely start with a reduced Gibbs law and fill using those kernels. Given the exterior of an enlargement as above, the retained spins there still have the reduced conditional law, since the exterior interiors depend only on exterior retained spins. Multiplying by the conditional kernels of the incident pieces restores the original weights. We may include any additional finite collection of whole interiors with their endpoints fixed outside whenever they are not incident. Thus every finite test region lies in an enlargement on which the conditional identities hold, and finite conditional consistency gives the identities on that region. The two maps are affine and continuous on cylinder tests. This extends the anchor calculation of \cite[\S7.1]{Sparse}.
\end{proof}

\subsection{Propagation through weak edges}

The reduced graph has maximum degree three. Each edge has an independent interaction, weak everywhere on \(B\) and weak off the copies on \(A\). We recall the boundary estimate of \cite[\S7.1]{Sparse}, using the self-avoiding walk recursion of Weitz \cite[\S3]{Weitz}, the ratio form of Nair and Tetali \cite[Theorem~2.6]{NT} and the log-ratio bound of Zhang \cite[Lemma~3.1 and proof of Theorem~3.1]{Zhang}.

Fix a site \(x\) and an integer \(k\ge1\). Allow different exterior spins at graph distances at least \(k\) and any common additional pins. At fixed interactions the difference of the two means at \(x\) in absolute value is at most
\begin{equation}\label{eq:influence}
 D_k(x)=2\sum_{\pi=(e_1,\ldots,e_k)}
                    |K_{e_k}|\prod_{j<k}\tanh|K_{e_j}|,
\end{equation}
where the sum is over self-avoiding paths starting at \(x\). In fact, delete \(x\) and compute its half log odds from the ratio of partition sums for its two signs. Telescope by changing each neighbor's field shift in turn from \(-K_{xy}\) to \(K_{xy}\). For the neighbor \(y\) with half log odds \(u\) in the deleted graph, omitting its own shift but keeping the others where they are in the telescope, the contribution is
\[
 \frac12\log\frac{1+\tanh K_{xy}\tanh u}{1-\tanh K_{xy}\tanh u}
     =\atanh(\tanh K_{xy}\tanh u).
\]
Its derivative in \(u\) has magnitude at most \(\tanh|K_{xy}|\), and its range has length \(2|K_{xy}|\), including pinned limits. The shifts agree between the two calculations. Recurse on the smaller graph until hitting a common pin, which contributes zero discrepancy, or reaching depth \(k\), where the range bound suffices. Deleted vertices cannot recur. Taking the final hyperbolic tangent to recover the mean costs at most one in Lipschitz constant. This proves \eqref{eq:influence}, also for Gibbs laws by conditioning on the exterior.

If the first \(k\) steps use only weak edges, independence along each path and the bound \(3\cdot2^{k-1}\) on their number give
\begin{equation}\label{eq:ED}
 \E D_k(x)\le6\,\E_{P_1}|K|\,(2p)^{k-1}.
\end{equation}
For joint laws on finitely many sites expose the spins successively, coupling them until the first discrepancy. Earlier matched spins are common pins, and every finite assignment has positive probability. Thus the sum of the individual bounds controls total variation. On \(B\), \eqref{eq:ED} is summable in \(k\) at every anchor, so almost surely \(D_k(x)\to0\) at all anchors simultaneously. All Gibbs laws then agree on every cylinder. Lemma~\ref{lem:eliminate} proves uniqueness on \(B\). The same proof gives uniqueness on the isolated background after removing the bridges and copies.

\subsection{A block may be far from its attachment}

For \(z\in\Z^3\) put \(t(z)=\dist_\infty(z,\rho S)\). We claim that on \(A\),
\begin{equation}\label{eq:pointwise}
 \E\Delta_b(z)\le C_b e^{-c t(z)} .
\end{equation}
At an anchor \(u\) all paths of length at most \(c_1t(u)-C_1\) use only weak edges, for suitable \(c_1>0,C_1\). Indeed every strong edge has both anchors within \(W_0\) of \(\rho S\), and one reduced edge changes the physical position by at most \(D\).

For the observations in \(A\cap C_b(z)\), replace each observation in a box or its connecting path by a request for the single attachment spin. Next request the two anchors of any replacement interior still needed, retaining an anchor itself if already requested. The resulting list has at most \(2(2b+1)^3\) entries. By Lemma~\ref{lem:eliminate}, conditional on this list the joint observations have a kernel common to all Gibbs states. Several observations in the same piece use its joint kernel.

Every requested anchor \(u\) satisfies
\begin{equation}\label{eq:near}
 t(u)\ge c_2t(z)-C_b
\end{equation}
for a fixed \(c_2>0\). For ordinary edge interiors only a bounded displacement beyond \(b\) is needed. For an observation in an addition of Section~\ref{sec:boxes}, let \(v\) be its attachment in the scaled tile of original side \(h\ge h_0\). The whole tile lies at distance greater than \(\rho h\) from \(\rho S\). Consequently
\[
 t(z)\le b+\rho h+t(v)\le b+2t(v).
\]
A bounded further move from \(v\) to an anchor preserves \eqref{eq:near}. This is where we use the distance rule for subdividing the tiles.

For \(t(z)\) large, take \(k\) proportional to \(t(z)\), rounded down with a small enough factor for the weak-edge bound at every requested anchor. Total variation contracts under the common kernel. Summing \eqref{eq:ED} over the list gives \eqref{eq:pointwise}, with bounded \(t(z)\) covered by increasing \(C_b\). The diameter is measurable. The event that it is at least a given threshold is the projection of a closed condition on the bonds and two Gibbs laws, since the diameter is attained and finite marginal distances are continuous. Compactness of the space of spin laws makes this projection closed.

For any integer \(j\ge0\) the number of lattice sites in \(W\) with \(t(z)\le j\) is at most
\[
 C(1+j)^3(1+r+j)^\lambda .
\]
Indeed cover by the \(j\)-neighborhoods of points of \(\rho S\) in the enlarged cube and apply \eqref{eq:occupancy}. Summing \eqref{eq:pointwise} by distance now gives \(O_b(r^\lambda)\), proving \eqref{eq:sum}. For the centered cubes of radii \(2^i\) the probability that the sum exceeds \(2^{i\kappa}\) is \(O_b(2^{-i(\kappa-\lambda)})\). Borel--Cantelli, monotonicity in the radius and the countably many choices of \(b\) give \eqref{eq:as}.

\section{Pure states from products}\label{sec:products}

For the rest of the proof work on \(A\) in either construction. We now retain more spins than in Section~\ref{sec:influence}. Let \(Y_i\), \(i\ge1\), be the full physical expansion of \(X_i\), including all its edge interiors. Let \(Y_0\) be the physical background including any finite box additions. These are disjoint. The remaining spins are the interiors of the bridges, each of which has a single endpoint in a copy and a single endpoint in \(Y_0\).

In isolation \(Y_i\), \(i\ge1\), has an asymmetric Gibbs state almost surely, by Lemmas~\ref{lem:limit} and~\ref{lem:eliminate} applied to its strong edges. This holds simultaneously over the countable family. It also has an asymmetric pure state. Indeed choose an odd monomial with nonzero mean, give it the appropriate sign, and maximize its expectation. On the compact face of maximizers successively maximize each of a countable list of all cylinder probabilities. The nested compact faces have a singleton intersection because cylinder probabilities determine a law. That point is extreme and has positive expectation of the signed monomial. The same procedure gives a pure state in any nonempty compact face.

\subsection{The cost of connecting the copies}

Eliminate only the bridge interiors. For \(w\in\mathcal I\) write \(u_w,v_w\) for its physical endpoints on the copy and background respectively. Its effective interaction \(h_w\) satisfies
\[
 \tanh h_w=\prod_{j=1}^{L l_w}\tanh K_j
\]
with independent weak interactions, by the series rule. Convexity gives \(\atanh(xy)\le y\atanh x\) for \(0\le x<1\), \(0\le y\le1\). Keeping the first interaction and averaging over the others yields
\begin{equation}\label{eq:cost}
 \E|h_w|\le \E_{P_1}|K|\,p^{Ll_w-1}.
\end{equation}
There are at most \(C(1+n)^q\) centers at distance \(n\) from \(o\) in \(U_0\). By \eqref{eq:length} and \(p<1/4\), the right hand side of \eqref{eq:cost} decreases faster than any inverse power of \(n\). Hence almost surely
\begin{equation}\label{eq:sumbridge}
 \sum_{w\in\mathcal I}|h_w|<\infty,\qquad
 \Phi(\sigma)=\sum_{w\in\mathcal I} h_w\sigma_{u_w}\sigma_{v_w}
\end{equation}
defines a bounded continuous function by uniform convergence.

For such bonds \(T_\Phi\) of \eqref{eq:tilt} is a homeomorphism from the Gibbs set of the disjoint union of all \(Y_i\) onto the Gibbs set with the effective bridge interactions. Conditioning on a finite set cancels all terms of \(\Phi\) outside it, and the inverse uses \(-\Phi\). Both maps preserve extremality by the same reweighting of convex decompositions as for finite changes.

\begin{proposition}\label{prop:product}
Almost surely every pure state on \(A\) is obtained uniquely by choosing one pure state of each isolated \(Y_i\), \(i\ge0\), taking their product, applying \(T_\Phi\), and filling the bridges by their conditional kernels. Every such choice gives a pure state. The map from these choices to the resulting state is continuous in the product topology.
\end{proposition}
\begin{proof}
By \eqref{eq:sumbridge} and Lemma~\ref{lem:eliminate} it remains to identify the extreme Gibbs laws on the disjoint union. General Gibbs laws there may have dependent components.

Recall the tail characterization of extreme Gibbs laws \cite[Theorem~6.58]{FV}. The tail consists of events measurable outside every finite set. A nontrivial tail event splits the law into two Gibbs laws by conditioning. Conversely suppose \(\mu=t\nu+(1-t)\nu'\) for Gibbs laws and \(0<t<1\). The bounded density \(d\nu/d\mu\) has a version measurable outside each finite set. In fact its conditional expectation given the exterior is the density of the exterior marginals, and multiplying both marginals by their common interior kernel recovers the original laws. The limsup of these exterior versions along an exhaustion is a tail-measurable version. Triviality makes it constant and forces \(\nu=\mu\).

In an extreme law on the union every component marginal is Gibbs and has trivial tail, since its tail events lift to tail events of the union. The marginal is therefore pure. Conditioning it on any positive-probability event of the other components again gives a Gibbs law, by the local conditional identities. Purity forces this law to be the same marginal. Thus each component is independent of all the others together, which gives the product assertion by iteration on finite collections.

Conversely a product of pure marginals is Gibbs. In any Gibbs decomposition of the product the marginals must stay fixed by their purity. The same conditioning argument forces each term of the decomposition to be a product, hence the original law. This proves the characterization. Continuity follows since a cylinder test of the product uses only finitely many factors, \(\Phi\) is uniformly approximable by finite sums, and each tested bridge has a finite conditional kernel.
\end{proof}

Choosing just one asymmetric pair on each \(Y_i\), \(i\ge1\), already gives a compact family parametrized by binary sequences. It remains to arrange that every single site distinguishes the chosen states even after taking absolute values.

\section{Separation by every spin}\label{sec:separate}

\subsection{Constancy on an open set of pure states}

We first isolate a consequence of the continuous bond law. Let \(\PP_J\) be the pure Gibbs states at bonds \(J\) on a fixed countable locally finite graph, and fix a countable base \(\mathcal O\) for the weak topology on the space of all spin laws.

Read~\cite[Lemma~1]{Read} studies separation by spatial averages under invariance assumptions. The abstract of Rangineeni~\cite{Rang} also discusses local perturbations and separation. Our argument works with a fixed graph, a single coordinate and relatively open subsets of the pure states.

\begin{lemma}\label{lem:patch}
With independent standard Gaussian bonds, zero field and fixed \(0<\beta<\infty\), almost surely the following holds for every site \(x\) and \(O\in\mathcal O\). If \(m_x\) is constant on \(\PP_J\cap O\), then for every \(\mu,\nu\) in this set and every common finite change of bonds,
\[
 m_x(T_\Psi\mu)=m_x(T_\Psi\nu),
 \qquad \Psi=\beta\sum_e\Delta J_e\sigma_e .
\]
\end{lemma}

The hypothesis concerns a whole relatively open set. We do not need to select a pair of pure states measurably in \(J\).

\begin{proof}
First we verify that for every open set \(V\) of spin laws the event \(\PP_J\cap V\ne\varnothing\) is Borel. Write \(\G_J\) for the compact Gibbs set. The event is equivalent to the existence of a rational finite linear combination \(f\) of cylinder indicators and a rational \(a\) such that
\begin{equation}\label{eq:cap}
 \max_{\mu\in\G_J}\mu(f)>a,\qquad
 \{\mu\in\G_J:\mu(f)\ge a\}\subset V .
\end{equation}
Indeed the maximizing face contains an extreme point. Conversely if an extreme \(\mu\) lies in \(V\), it lies outside the closed convex hull of \(\G_J\setminus V\). To see this, that hull is precisely the set of barycenters of probabilities on the compact complement in \(\G_J\), by compactness and approximation by finitely supported probabilities. A probability with extreme barycenter \(\mu\) must be concentrated at \(\mu\). Otherwise some cylinder expectation is nonconstant under it, and splitting at an intermediate value gives a nontrivial decomposition of \(\mu\). When the complement is nonempty, compactness separates \(\mu\) from its closed convex hull already in finitely many cylinder coordinates. Finite-dimensional separation followed by rational approximation in the strict gap gives \eqref{eq:cap}. For an empty complement take \(f=0\), \(a=-1\).

The tests in \eqref{eq:cap} are Borel by the closed graph of the Gibbs set and compactness of the spin law space. Use a countable union of closed threshold tests for the strict inequality and project the closed condition for a violation of the second test. Thus the event of constancy in the lemma is Borel as well. Failure can be tested by asking whether two open subsets of \(O\) cut out by a rational threshold on \(m_x\), one above and one below, both contain pure states.

Fix \(x,O\) and a finite set \(F\) of edges. Freeze the bonds outside \(F\) and let \(E\subset\R^F\) be the section of the constancy event. Suppose that at \(t\in E\) some pair in \(\PP_J\cap O\) has unequal tilted means at some other value of the bonds on \(F\). Near \(t\) both tilted states stay in \(O\) by continuity and remain pure. Thus in this neighborhood \(E\) lies in the zero set of their tilted mean difference.

As a function of the new values \(t'\), the difference after clearing positive denominators and canceling hyperbolic cosines is a polynomial in
\[
 z_e=\tanh\big(\beta(t'_e-t_e)\big),\qquad e\in F .
\]
Indeed each tilt uses the product of \(1+z_e\sigma_e\). The polynomial is nonzero by the assumed inequality at some setting. Its zero set has Gaussian measure zero in \(t'\), by the coordinate densities and induction on the number of variables. Consequently \(E\) has measure zero in this neighborhood.

To remove all such \(t\) at once, discard from \(E\) its intersection with each rational ball \(U\) for which \(E\cap U\) has Gaussian measure zero. These countably many sets cover every bad \(t\) just described. The discard is jointly measurable in the bonds, since the measure of \(E\cap U\) is obtained by integrating a Borel indicator for every fixed \(U\). Fubini and countability over \(x,O,F\) prove the lemma.
\end{proof}

\subsection{Disconnecting one copy and restoring one path}

Return to \(A\), fixing bonds in the probability-one event of Lemma~\ref{lem:patch}, Proposition~\ref{prop:product} and the preceding almost sure conclusions.

\begin{lemma}\label{lem:nonconstant}
For each \(x\in A\), neither \(m_x\) nor \(|m_x|\) is constant on any nonempty relatively open subset of \(\PP_J\).
\end{lemma}
\begin{proof}
Suppose \(m_x\) is constant on such a set. Choose a nonempty smaller set \(\PP_J\cap O\) with \(O\in\mathcal O\). By Proposition~\ref{prop:product} its preimage in the product of the spaces of pure states contains a basic open set. Only finitely many factors are restricted there. Choose an unrestricted \(i\ge1\) so that \(x\) belongs neither to \(Y_i\) nor to the interior of a bridge incident to \(Y_i\). Hold all the other factors fixed and use an asymmetric pure state \(\alpha\) of \(Y_i\) and its flip \(\bar\alpha\) as the two choices of factor \(i\). Lemma~\ref{lem:patch} says that the resulting states have equal means at \(x\) after \emph{every} common finite change of bonds.

Enumerate the bridges incident to \(Y_i\). In the first \(k\) of them set the very first physical edge at the \(Y_i\) end to zero. Each bridge has a single stem edge there. Its terminal partition sum becomes constant in the two endpoint signs, so exactly its term disappears from \(\Phi\). More explicitly, multiplying the old conditional kernel by the change of weight and integrating it gives the ratio of new to old terminal partition sums. This cancels the old interaction up to a constant and replaces the kernel by the new one. The product factors in Proposition~\ref{prop:product} stay fixed.

Let \(k\to\infty\). The sums in the two tilts converge uniformly by \eqref{eq:sumbridge}, and every finite collection of tested bridge kernels stabilizes. The limiting laws have \(Y_i\) independent of the rest, with laws \(\alpha\) and \(\bar\alpha\) on \(Y_i\) and a common law elsewhere. The detached interiors are attached only on the background side. The limiting laws satisfy the Gibbs identities with the indicated stem bonds zero, by locality. Their means at \(x\) still agree after any further common finite tilt. Indeed finite tilts are continuous and their compositions at each finite \(k\) were among the changes allowed by Lemma~\ref{lem:patch}. This passage to a limit avoids assuming any change-of-measure formula for the infinite set of physical stem bonds.

Choose a finite simple path in the original \(A\) from \(x\) to its first vertex \(y\) in \(Y_i\). First we make the means at \(y\) nonzero and opposite by a finite change internal to \(Y_i\). Choose an odd finite set \(H'\subset Y_i\) with \(\alpha(\sigma_{H'})\ne0\), where \(\sigma_D=\prod_{z\in D}\sigma_z\). There is a finite edge set \(F'\) in \(Y_i\) whose odd-degree set is \(H'\mathbin{\triangle}\{y\}\). Pair the vertices of this even set, join each pair by a path and take symmetric differences of the path edge sets. For dimensionless interaction increments \(\delta_e\) on \(F'\), the numerator of the tilted mean at \(y\), after canceling hyperbolic cosines, is
\[
 \alpha\bigg(\sigma_y\prod_{e\in F'}(1+\tanh(\delta_e)\sigma_e)\bigg).
\]
The coefficient of the full monomial in the \(\tanh(\delta_e)\) is \(\alpha(\sigma_{H'})\). The polynomial is nonzero somewhere in the open cube of available increments in these variables. This includes \(F'=\varnothing\) when no change is needed. Spin reversal gives the opposite mean for the other factor.

Now set to zero all edges incident to path vertices other than \(y\). This is a finite change, leaving the tilted law on \(Y_i\) unchanged since all its crossings were already off. The path vertices other than \(y\) are now independent fair spins independent of the rest, by their finite conditional law. Set the dimensionless interaction on each edge of the path to one, including the crossing to \(y\). Summing the path from the free end contributes a constant at \(y\). If the path length is \(k'\), the new mean at \(x\) is therefore
\[
  (\tanh 1)^{k'}\,m_y
\]
with \(m_y\) the corresponding tilted mean at \(y\). The two means at \(x\) are nonzero and opposite, contradicting their equality.

Finally, constancy of \(|m_x|\) at zero implies constancy of \(m_x\). At a strictly positive constant modulus, continuity fixes the sign on a nonempty smaller relatively open set. This also contradicts what we just proved.
\end{proof}

\subsection{One family for all sites}

\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
Give \(\G_A\) a metric inducing the weak topology. Its pure states form a countable intersection \(\bigcap_{j\ge1}V_j\) of relatively open sets. Indeed the nonextreme points are the union over \(j\ge1\) of the compact sets of midpoints of pairs of Gibbs laws at distance at least \(1/j\). Any nontrivial convex decomposition can be shortened symmetrically about the given point to represent it as such a midpoint.

Enumerate the sites \(x_1,x_2,\ldots\) of \(A\). Starting with the whole Gibbs set, construct two open children of each previously chosen open set, all meeting \(\PP_J\). At level \(n\) choose the \(2^n\) pure points for these children successively inside their respective parents. For each \(j\le n\) require the absolute mean at \(x_j\) to be positive and different from the values already chosen at that site \emph{anywhere at this level}. Each forbidden level set is relatively closed with empty interior in \(\PP_J\) by Lemma~\ref{lem:nonconstant}. Finitely many such sets cannot cover a nonempty relatively open set.

Surround the chosen points by open sets in \(\G_A\) of diameter at most \(2^{-n}\), with pairwise disjoint closures contained in the respective parents and in \(V_1\cap\cdots\cap V_n\). By continuity, for each \(j\le n\) the absolute means at \(x_j\) on these closures can be confined to pairwise disjoint intervals in \((0,\infty)\). Each infinite branch determines one pure state by compactness and the shrinking diameters. This gives a continuous injection from binary sequences, hence a homeomorphism onto a compact image \(\mathcal C\).

Every site is tested at all sufficiently late levels. Any two branches are separate at all levels following their first split, so their absolute means differ at every site. Positivity keeps each state distinct from its flip, and injectivity places distinct members in distinct pairs. There are at most continuum many spin laws on a countable graph because cylinder probabilities determine them. Together with Sections~\ref{sec:geometry} and~\ref{sec:influence}, this proves the theorem in both versions.
\end{proof}

\section*{AI assistance}
AI tools contributed to the proof development, literature searches, informal mathematical checks and drafting of this manuscript. The independent checks of the arguments were performed by AI agents. They do not constitute peer review or formal verification.

\end{document}